\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spec}{\operatorname{spec}}

\newcommand{\Om}{\Omega}
\newcommand{\mc}{\mathcal}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\allowdisplaybreaks
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={From Local Energy Densities to Mass Gaps and Quadratic Dispersion Bounds}}
\title{From Local Energy Densities to Mass Gaps and Quadratic Dispersion Bounds}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
Locality puts a geometric constraint on how a conserved density
can act on low energy states. We derive two consequences from one
wave equation argument. In a relativistic theory with a local
energy density, a vacuum threshold $m$ in the connected two-point
function of that density forces a full energy gap of at least $m/2$.
The factor is attained by a free massive scalar field. On a
translation invariant quantum spin lattice the same argument gives
local upper quadratic supports for excitation thresholds, under
a gap assumption on the density alone. In particular, in a
frustration-free vacuum representation the bottom of the positive
energy spectrum is quadratically soft at every gapless momentum,
including within suitable invariant sectors. In those sectors the
square root of the lower edge is globally Lipschitz. This is an infinite
volume assertion. It does not require an isolated particle pole.
With a unique spatially invariant vector up to scale, a gapless
Hamiltonian and a gapped density force the positive spectrum to
accumulate at zero at every momentum, even for a degenerate ground space.
\end{abstract}

\section{Two thresholds}
Use the translation convention $U(t,x)=\exp(i(tH-x\cdot P))$,
with $H\ge0$. The transform of $\exp(i(t\omega-x\cdot k))$
is concentrated at $(\omega,k)$. Write $\Om$ for a translation
invariant unit vector. We distinguish the energy support of
a local density $D$ applied to $\Om$ from the spectrum of the
generator $H$ it integrates to. Subtract the vacuum expectation
from $D$ throughout. For a relativistic theory assume the usual
spectrum condition, vacuum cyclicity for the local field algebra,
and tempered local fields in the Wightman sense on a common invariant
domain containing their smeared products on the vacuum. We take $D$ Hermitian,
bosonic and local relative to these fields. Work in a vacuum representation with
one vacuum. The local translation identity we use is
\begin{equation}\label{ward}
 \int_{\R^d}\ip{\psi}{[D(t,x),B]\Om}\,dx
                         =\ip{\psi}{H B\Om}.
\end{equation}
Here $d\ge1$, $B$ ranges over finite products and sums of fields
smeared in bounded spacetime regions, and the identity is
distributional in $t$. It suffices to have it for
$\psi=h(H,P)B\Om$, $h\in C_c^\infty$. One may first state the
identity on the field domain, then smear a translate of the bra
with a Schwartz function. Spatial integration is local on bounded
time intervals. Conservation gives time independence, and the
normalization is that the conserved charge implements translations.
Thus the hypothesis concerns the physical energy density, not an
arbitrary interpolating field.

\begin{theorem}\label{rel}
Under these hypotheses, suppose the vector distribution
$D(t,x)\Om$ has Fourier support in $\{\omega\ge m\}$, $m>0$.
Then $\spec H\cap(0,m/2)=\varnothing$.
\end{theorem}

In particular let $\Delta=\inf(\spec H\setminus\{0\})$ and let
$m_D$ be the lower edge seen by the centered density. For a
nontrivial theory as above,
\begin{equation}\label{twosided}
                      \Delta\le m_D\le 2\Delta .
\end{equation}
The left inequality is immediate. The right inequality is a converse
to a spectral test on a distinguished observable. It is important
that the spatial integral of the commutator is prescribed. A local
field in a decoupled massive factor need say nothing about a
massless factor.

For the spin system write $e(k)$ for the lower edge of the closed
joint spectral support on the orthogonal complement of $\ker H$
at momentum $k\in\R^d/(2\pi\Z)^d$, allowing $+\infty$ at an empty
fiber. The definition uses the support of the joint projection-valued
measure, not a choice of direct-integral fibers modulo null sets.
\begin{theorem}\label{ffintro}
In the ground state representation of a translation invariant
finite-range frustration-free spin system with finite on-site
dimension, if $e(k_0)=0$ then
\[
                    e(k_0+q)\le C |q|^2
\]
near $q=0$. The constant can be taken from any fixed exponential
Lieb--Robinson bound. This holds also on a nonzero closed subspace
of $(\ker H)^\perp$ reducing translations and every local energy term,
with $e$ defined on that subspace.
\end{theorem}
We assume a translation invariant frustration-free state and the
standard strongly continuous ground state dynamics. The more general
statement in Section~\ref{spin} does not need frustration freeness.
The argument uses the wave method of Jost, Lehmann and Dyson
\cite{Dyson}. We give the support proof because the lattice version
has periodic momentum, a finite extra coordinate and exponentially
small tails outside a cone.

\section{Propagation of missing frequencies}
Use $(t,x)$ in physical space and $(\omega,k)$ in frequency
space. Fix a speed $c>0$ and use the scaled frequency $z=ck$.
All statements about periodic momentum are made on its Euclidean
cover. Let $C$ be a tempered distribution in physical space and
$F(\omega,z)=\widehat C(\omega,z/c)$ in the sense of distributions.
We use two types of locality.
\begin{enumerate}
\item[(i)] $C$ is supported in $|x|\le c|t|+R$ for a fixed $R$.
\item[(ii)] $C$ is a lattice distribution, a sum of point masses
in $x\in\Z^d$ with coefficients satisfying
\[
 |C(t,x)|\le C_0\min(1,\exp[-a(|x|-v|t|)]) ,\qquad 0<v<c,\ a>0 .
\]
\end{enumerate}
Put $S=\infty$ in (i) and $S=a\sqrt{c^2-v^2}$ in (ii).
In the space $(\omega,z,s)$ use the Minkowski metric
$d\omega^2-|dz|^2-ds^2$. A diamond between two timelike separated
points means the intersection of the open chronological future
of the earlier point with the open chronological past of the later
one.

\begin{lemma}[Wave continuation]\label{wave}
After convolution of $F$ with a suitable smooth approximate identity
supported in a ball of radius $\epsilon$, the result $F_\epsilon$
extends to a smooth wave $W(\omega,z,s)$, $|s|<S$, with
\[
  W|_{s=0}=F_\epsilon,\qquad \partial_s W|_{s=0}=0,\qquad
  (\partial_\omega^2-\Delta_z-\partial_s^2)W=0 .
\]
If $F_\epsilon$ vanishes near a closed timelike segment in $s=0$,
$W$ vanishes in its diamond whenever the closed diamond is in
$|s|<S$. Finally if $W$ vanishes near
$\{\omega=T,\ |z|^2+s^2\le T^2\}$ for $0<T<S$, then
$F_\epsilon$ vanishes near $(0,0)$.
\end{lemma}
\begin{proof}
Use a compactly supported Gevrey mollifier of order strictly
between 1 and 2, scaled in the frequency variables. Its inverse
transform $g_\epsilon$ and each fixed derivative decay like
$C\exp(-b|(t,x)|^\gamma)$, $\gamma>1/2$, with constants allowed
to depend on the derivative and scale. For example take a normalized
product of rescalings of $\exp(-(1-u^2)^{-2})$ on $|u|<1$,
zero elsewhere. Cauchy's formula on disks of radius a small fixed
multiple of $1-|u|$ bounds its $j$th derivative by
$C^{j+1}(j!)^{3/2}$ after maximizing
$r^{-j}\exp(-b/r^2)$. Integration by parts with $j$ proportional
to the frequency to the power $2/3$ gives the asserted decay,
also after multiplying the bump by fixed polynomials.

In the original variables take the transform in $(t,x)$ of
\[
       g_\epsilon(t,x)C(t,x)
       \cos\!\left(s\sqrt{t^2-|x|^2/c^2}\right)
\]
at $(\omega,z/c)$, with the normalization of $g_\epsilon$ chosen
for convolution. The cosine denotes its entire series in the
radicand. In (i) one can insert a smooth cutoff equal to one on a
neighborhood of the support and supported in a slightly larger
thick cone. There the growth for bounded $s$ is at most a polynomial
times $\exp(C_s\sqrt{1+|t|})$, including fixed derivatives.
Indeed on a unit complex neighborhood the radicand differs from a
nonnegative real number by $O(1+|t|)$, so the imaginary part of
its square root is $O(\sqrt{1+|t|})$. Use Cauchy estimates for
derivatives in $t,x$ and direct differentiation in $s$.
The cutoff may be taken with bounded derivatives using a smoothed
$|t|$. This justifies pairing and differentiating.
In (ii), outside $|x|\le c|t|$, one has
\[
 |x|-v|t|\ \ge\sqrt{c^2-v^2}\sqrt{|x|^2/c^2-t^2},
\]
by squaring. Thus on compact subsets of $|s|<S$ the sum and
integral converge with all required moments. Inside the cone the
cosine is bounded. The wave equation follows by differentiation.

For continuation, the plane $s=0$ is noncharacteristic. Zero
Cauchy data give a zero neighborhood of the segment by Holmgren
uniqueness (extend by zero across the plane on each side).
Make a Lorentz transformation in $(\omega,z)$ to put the segment
on the time axis, with tips at $\pm T_1$. To fill its diamond
use the surfaces
\[
 \sqrt{|z|^2+s^2}=\lambda (T_2-\sqrt{\omega^2+\delta^2}),
 \quad 0<\lambda<1,\quad \delta<T_2<T_1 ,
\]
where the right side is positive. They are noncharacteristic
since the radial speed is strictly less than one. The tips and
small surfaces are in the initial open zero set. A first contact
with the support on a positive-radius surface is impossible by
Holmgren uniqueness, by compactness of the swept closed regions
up to any fixed $\lambda<1$. Let $\lambda$ increase to one,
$\delta$ decrease to zero and $T_2$ increase to $T_1$.
The final assertion is ordinary finite propagation for the Cauchy
problem in $\omega$, with a small enlargement by compactness.
\end{proof}

\begin{lemma}[Asymmetric gap]\label{asym}
In case (i) with $c=1$, suppose
\[
 \supp F\ \subset\
   \{\omega\le E-|z-p|\}\ \cup\ \{\omega\ge m\},
          \qquad 0\le E<m .
\]
Then $F=0$ on $2E-m<\omega<m$.
\end{lemma}
\begin{proof}
For the mollified data use $E'=E+2\epsilon$ and $m'=m-\epsilon$.
Fix $E'<T<m'$. At time $T$ the lifted wave vanishes for
all $z$ and $|s|<m'-T$. To see this, choose a unit vector $u$
pointing from $p$ towards $z$ (arbitrary if they agree), and use
the base segment with endpoints
\[
 (E'-|z-p|-L+\delta,z+Lu,0),\qquad(m'-\delta,z,0).
\]
The entire segment is in the open zero region, since the norm
along this ray is affine. Choose $\delta>0$ small. The upper endpoint
is strictly in the future of $(T,z,s)$, and for large $L$ the lower
one is strictly in its past since
\[
    T-E'+|z-p|+L-\delta > \sqrt{L^2+s^2}.
\]
The diamond assertion applies. Finite propagation backwards
from $T$ gives vanishing at $s=0$ for $2T-m'<\omega\le T$.
Let $T\downarrow E'$ and use also the given zero region above
$E'$. Then let $\epsilon\downarrow0$ on compact subsets.
\end{proof}

\section{The energy density of a relativistic theory}
\begin{proof}[Proof of Theorem~\ref{rel}]
Suppose there is positive spectrum strictly below $m/2$.
Choose $E<m/2$ and $\delta>0$ with $E+\delta<m/2$, and a
spectral packet in $0<\omega<E$, $|k-p|<\delta$ with nonzero
projection. By cyclicity some local $B\Om$ has nonzero projection
there. Choose a smooth nonnegative compact multiplier $h$ there
such that for $\psi=h(H,P)B\Om$,
$\ip{\psi}{HB\Om}>0$.

The commutator matrix element $C(t,x)$ on the left of
\eqref{ward} before spatial integration satisfies (i), since
$B$ has bounded localization. In the first ordering
$\ip{\psi}{D(t,x)B\Om}$ the transfer is the bra momentum minus
a point of the positive cone. Thus
$\omega\le E+\delta-|k-p|$. In the second ordering
$\ip{B^*\psi}{D(t,x)\Om}$ the support has $\omega\ge m$.
These support statements use only the ordinary spectrum condition
for Wightman distributions: translate the bra cluster independently
and take its Fourier multiplier $h$ before projecting to the
transfer variable. Equivalently, smear $D$ in a compact spacetime
region, use the spectral support of the two neighboring translation
variables in the matrix element, and take an approximate identity.
The bra is a Schwartz superposition of translates of local field
products, so these pairings are on the field domain.

By Lemma~\ref{asym} the whole commutator has a frequency gap
about $\omega=0$, uniform in spatial momentum. Spatial integration
preserves this gap. Indeed first insert a smooth spatial cutoff,
then increase its radius to infinity. Against a Schwartz time
test this converges distributionally by the thick cone support
and temperedness, using a fixed cutoff to a slightly larger cone.
Equation~\eqref{ward} gives a nonzero constant instead.
This contradiction proves the assertion.
\end{proof}

The same proof for a conserved current shows that a vacuum
threshold $m$ for its density excludes charge matrix elements
$\ip{\psi}{QB\Om}$ for the indicated low energy packets when
the local commutator implements $Q$ and $Q\Om=0$.
For energy, \eqref{twosided} is sharp at the upper end: the
normal ordered energy density of the free real scalar of mass $M$
has only a two-particle creation term on the vacuum. This gives
$m_D\ge2M$ while $\Delta=M$, and the theorem gives the reverse
inequality.

\paragraph{A Euclidean test.}
For a centered Hermitian scalar density component let $d\rho_D$
be the positive tempered joint spectral measure of the vacuum
two-point function. In a theory with the standard Euclidean
continuation, at zero spatial separation and positive Euclidean
time the connected autocorrelation is
\[
              C_D(t)=\int e^{-t\omega}\,d\rho_D(\omega,k).
\]
Here one uses the reflection-positive pairing for this component,
and positive time excludes contact terms. The cone condition
ensures convergence. For any nonzero measure of this kind
$-\lim_{t\to\infty}t^{-1}\log C_D(t)=m_D$: use a fixed positive
time for the upper estimate on $C_D$ and any finite-mass portion
below $m_D+\epsilon$ for the lower one.
Thus a bound $C_{T_{00}}(t)\le C e^{-mt}$ for all sufficiently
large $t$ suffices for a full gap $m/2$. Integrating over all space
would instead test the total Hamiltonian, which annihilates the
vacuum. The pointwise spatial prescription matters.

\section{Quadratic upper supports on a lattice}\label{spin}
Use lattice spacing one and $\T^d=\R^d/(2\pi\Z)^d$. Let $D_x$
be translates of a bounded local energy density, centered in a
translation invariant ground state. Put $D(t,x)=e^{itH}D_x e^{-itH}$.
Assume a spectral threshold $m>0$ for $D_0\Om$, meaning
$\mathbf 1_{[0,m)}(H)D_0\Om=0$. Allow $m=\infty$ when
$D_0\Om=0$. We require two locality properties for bounded local
$B$ in a cyclic algebra:
\begin{align}
  \|[D(t,x),B]\|&\le C_B\min(1,e^{-a(|x|-v|t|)}), \label{lr}\\
  \sum_x [D(t,x),B]\Om&=H B\Om . \label{sumward}
\end{align}
Here $a,v>0$ are common. The series converges for each $t$.
For standard translation invariant finite-range spin interactions,
\eqref{lr} is a Lieb--Robinson bound \cite{LR}.
For \eqref{sumward}, use finite-volume dynamics with Hamiltonian
the sum of the terms wholly inside the box. Its time-translated
sum is unchanged. The commutator with $B$ at time zero stabilizes
as the box increases and implements the infinitesimal dynamics.
Pass to the limit at fixed $t$ by the volume uniform bound
\eqref{lr} and convergence on local observables.

Let $\mc K$ be a nonzero closed subspace reducing translations and
every $D_x$. Write $e(p)$ for its lower spectral edge as in
Theorem~\ref{ffintro}, but now using the entire joint spectrum
on $\mc K$. In particular use $\mc K$ equal to the full space if
no sector reduction is made. The function $e$ is nonnegative,
periodic and lower semicontinuous by closedness and compactness
of bounded energy intervals.

\begin{theorem}\label{para}
Fix $c>v$ and
\[
  0<T<\min\{a\sqrt{c^2-v^2},m/2\},\qquad
  0<r<\min\{a\sqrt{c^2-v^2}-T,m-2T\}.
\]
At every joint spectral point $(E,p)$ on $\mc K$ with $E>0$
there is $b\in\R^d$, $|b|\le c$, such that, simultaneously
for $c|q|\le r$,
\begin{equation}\label{parab}
 e(p+q)\ \le\ E+b\cdot q+\frac{c^2}{2T}|q|^2 .
\end{equation}
The same assertion holds on the closure of the positive spectral
points. In particular at a zero-energy point in that closure
one can and must take $b=0$.
\end{theorem}

\begin{proof}
Choose shrinking bounded open packets about $(E,p)$ separated from
zero energy. In each, cyclicity gives a local $B_j$ such that
$\psi_j$, the orthogonal projection of $B_j\Om$ onto the packet
in $\mc K$, satisfies $\ip{\psi_j}{HB_j\Om}>0$.
Let $F_j$ be the transform, in the scaled coordinates $(\omega,z)$,
of $\ip{\psi_j}{[D(t,x),B_j]\Om}$.
The origin belongs to $\supp F_j$ by \eqref{sumward}.
Indeed the time transform of the sum in $x$ is a nonzero multiple
of the point mass at zero. After testing in time frequency by any
compact smooth function the spatial Fourier series is smooth:
all its absolute moments are finite by \eqref{lr} and rapid decay
of the inverse time test. Thus evaluation at zero spatial frequency
here is legitimate.

The second ordering of the commutator has support in
$\omega\ge m$. In the first ordering we can project $B_j\Om$
onto $\mc K$, since the density and translations reduce it.
The transfer is a point in the closed packet minus a point in
the joint support on $\mc K$. In particular, if
\[
                    E-e(p-z/c)<\omega<m,
\]
a neighborhood of $(\omega,z)$ misses $\supp F_j$ for all large
$j$. This assertion is uniform on compact subsets of the indicated
open region. For otherwise take a converging sequence of transfers
and use closedness of the sector spectrum. This use of spectral
support for bounded observables follows directly by applying the
joint spectral resolution in the bra and ket variables separately.

Mollify $F_j$ as in Lemma~\ref{wave} with radius $\epsilon_j<1/j$
so small that the mollified data are nonzero somewhere in the
$1/j$ ball about the origin. This is possible by distributional
convergence. Let $W_j$ be the resulting wave. By finite propagation
there must be points $(T,z_j,s_j)$ in its support with
$|z_j|^2+s_j^2\le (T+3/j)^2$ for all sufficiently large $j$.
Otherwise the wave and its time derivative would vanish on the
backward data ball needed for every point of the $1/j$ ball.
Take a subsequential limit $(T,z_*,s_*)$ with
$|z_*|^2+s_*^2\le T^2$.

For every $u$ with $|u|\le r$ set
$R_u=(|z_*-u|^2+s_*^2)^{1/2}\le T+r$. We claim
\begin{equation}\label{hole}
                      T-E+e(p-u/c)\le R_u .
\end{equation}
If this failed, take $R'>R_u$ strictly below
$T-E+e(p-u/c)$, $m-T$ and $a\sqrt{c^2-v^2}$.
The whole vertical segment $[T-R',T+R']$ at $z=u,s=0$ lies
strictly in the open region just identified. For large $j$ its
neighborhood is free of the mollified data. Its diamond contains
$(T,z_*,s_*)$ in its interior, contradicting Lemma~\ref{wave}
and convergence of the support points.

Finally
\[
 R_u\le\sqrt{T^2-2z_*\cdot u+|u|^2}
       \le T-\frac{z_*}{T}\cdot u+\frac{|u|^2}{2T}.
\]
Set $u=-cq$ and $b=cz_*/T$. The single support point works for
all $q$. Pass to limits of positive spectral points by compactness
of the possible $b$ and lower semicontinuity of $e$. If $E=0$,
nonnegativity in opposite directions implies $b=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ffintro}]
Take each untranslated local term positive, subtracting its local
minimum. A finite list per cell can be added together. Frustration
freeness gives $D_x\Om=0$ for all $x$. Every vector in $\ker H$
is killed by every $D_x$. Indeed for $\phi=B\Om$ the time-zero
generator identity gives
\[
             \ip{\phi}{H\phi}
               =\sum_x\ip{\phi}{D_x\phi}\ge\ip{\phi}{D_y\phi}
                       \quad\text{for each }y .
\]
Local vectors are a core. To recall why, iterated commutators
of a local $B$ with the interaction have norms bounded by
$C_B C^n n!$ for a constant $C$ that may be enlarged for $B$:
each contributing sequence adds at most a fixed number of sites
per step, and there are at most a fixed multiple of the current
support size choices for the next term. Thus the dense invariant
domain consists of analytic vectors and is a core by the analytic
vector theorem. The inequality extends by graph approximation.
Positivity proves the assertion about $\ker H$.
Consequently $(\ker H)^\perp$ reduces the local terms, and its
spectral support is the closure of its positive part.
Theorem~\ref{para} with $m=\infty$ proves the claim in this sector
and likewise in the sectors in the statement.
\end{proof}

\paragraph{A global bound.}
In any nonzero sector in Theorem~\ref{para} contained in
$(\ker H)^\perp$, put $C=c^2/(2T)$. Then
\[
 |\sqrt{e(p)}-\sqrt{e(p')}|\le\sqrt C\,\mathrm{dist}(p,p')
\]
for the flat torus distance. Indeed all support points are limits
of positive ones. Starting at any such point, iterate
\eqref{parab} in steps of length at most $r/c$. This gives finite
bottom energy at every momentum, attained by closedness.
On a line of unit direction $u$ in the universal cover the function
$F(t)=e(p+tu)-Ct^2$ has an affine upper support on a fixed
neighborhood of every point. It is concave on every interval
shorter than $r/c$, being the infimum there of these affine
supports. By subdividing into equal small steps the successive
secant slopes are nonincreasing, hence concavity holds globally.
At $t=0$ the supporting line therefore dominates everywhere.
In particular $0\le e(p)+t b\cdot u+Ct^2$ for every real $t$.
The discriminant gives $|b\cdot u|\le2\sqrt{Ce(p)}$.
Substitution and reversal of the endpoints prove the bound.
This extension uses the restriction on the kernel, since a
zero-energy point isolated from positive energies need not admit
the initial support estimate.

\paragraph{Optimizing the constant.}
For a fixed exponential bound \eqref{lr}, put
$T_0=\min(av,m/2)$. In the global square-root estimate one can use
\[
 C_*=\frac{v^2}{2T_0}+\frac{T_0}{2a^2}.
\]
Indeed for $0<T<T_0$ let $c$ decrease to
$\sqrt{v^2+(T/a)^2}$ after passing to the global estimate.
Then let $T$ increase to $T_0$. This order matters since the initial
radius may shrink to zero. The expression is minimized there by
differentiation on $0<T\le m/2$. In particular $C_*=v/a$
in the frustration-free case.

\paragraph{Consequences and scope.}
The same argument with the full space shows that a gapless point
with a strictly positive linear lower bound in even one direction
rules out a vacuum gap for the local energy density. In a sector
contained in $(\ker H)^\perp$, \eqref{parab} gives, at a gapless
point $p$ and each small nonzero $q$, normalized trial vectors of
energy at most $(c^2/(2T)+1)|q|^2$ in arbitrarily small momentum
neighborhoods of $p+q$. This follows by taking nonzero projections
onto neighborhoods of the bottom spectral point. It does not assert
that a particular dispersion branch is quadratic. The infimum
may come from many particles.

Masaoka, Soejima and Watanabe \cite[Conjecture 2]{MSW} ask for
finite periodic systems with exact translation eigenstates and
an $O(L^{-2})$ correction. Our statement is a thermodynamic version
in a fixed ground state representation. A low finite-volume state
may escape that representation. Also, a momentum grid has no open
intervals on which to apply the wave continuation step.
The companion construction \emph{Frustration-Free Counterexamples
to Two Periodic Spectral Gap Conjectures} \cite{periodic} demonstrates the distinction.
The blank vacuum has an infinite-volume gap, but the periodic gaps
vanish in sectors with active letters on the entire torus.
For work on dynamical exponents using ground state correlations
see \cite{MSW2}.

\subsection{Propagation to every momentum}
We describe a consequence that also explains why the sector version
of Theorem~\ref{para} is useful.

\begin{corollary}\label{allmom}
In a translation invariant finite-range spin system assume the
spatially invariant vectors are just $\mathbb C\Om$. Suppose the centered local energy density
has a positive vacuum threshold (including the case in which it
annihilates the vacuum). No uniqueness of the ground state is required.
If there is no energy gap, the support on $(\ker H)^\perp$
contains $(0,k)$ for \emph{every} lattice momentum $k$.
\end{corollary}
\begin{proof}
We use the spectral additivity principle of Bachmann, Dybalski and Naaijkens \cite{bdn}. We verify it here with spatial ergodicity alone. The full joint spectrum is closed under addition, with
momentum added on the torus. Here are details for this setting.
Around each of two spectral points take arbitrarily small open
neighborhoods. Smear bounded local observables under spacetime
translations against rapidly decreasing kernels with smooth
Fourier multipliers supported in these neighborhoods. By cyclicity
we can thus obtain quasi-local operators $A,B$ with $A\Om$ and
$B\Om$ nonzero. Their energy--momentum transfers are in the
respective neighborhoods. This follows by the two spectral
resolutions on either side of the observable, or by first testing
between vectors of compact spectral support and applying Fourier
inversion. A spatial translate $B_y$ has the same transfer bound.
Thus $A B_y\Om$ has support in the sum of the closed transfer sets.
Its squared norm averaged over growing spatial cubes tends to
$\|A\Om\|^2\|B\Om\|^2$. Indeed $\|[A^*A,B_y]\|\to0$ by local
approximation, and the mean ergodic theorem on
$\ip{\Om}{A^*A (B^*B)_y\Om}$ gives the claim. Some product is
nonzero. Shrink the neighborhoods and use closedness. In particular
the sum of positive energy points stays in the positive spectrum.

By compactness of the momentum torus there are spectral points
$(E_j,p_j)$ with $E_j>0$, $E_j\to0$ and $p_j\to p$.
Apply Theorem~\ref{para} in the full space at $(0,p)$.
For fixed $k$ choose $q_N$ with $N(p+q_N)=k-p$ modulo $2\pi$
and $|q_N|\le\pi\sqrt d/N$. For large $N$ the point
$(e(p+q_N),p+q_N)$ belongs to the joint spectrum by closedness
and has energy at most $C|q_N|^2$. Add $N$ copies and one point
$(E_N,p_N)$. The resulting energy is strictly positive and at most
$C\pi^2 d/N+E_N$, and its momentum tends to $k$. Every positive
spectral point belongs to the support on $(\ker H)^\perp$.
This last extra summand avoids any restriction on the momenta of
zero-energy vectors.
\end{proof}
This conclusion is about total spectral support. It need not
survive restriction to a sector, since adding excitations may
change a conserved quantum number.

\section{The remaining infrared question}
A possible application of Theorem~\ref{rel} is to a continuum
Yang--Mills construction with the local translation identity.
One would need to verify the identity on the required field domain
and prove exponential decay at positive Euclidean times of the
centered energy-density autocorrelation in the \emph{same} phase.
The theorem supplies neither estimate for a concrete gauge theory.
It is a reduction of the required observable family.
A statement just about a scalar trace, a finite time range, or
an unscaled lattice distance does not supply the stated hypothesis.

\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/local-energy-spectral-gaps/tree/v1.0}{versioned repository}
includes Lean checks of selected steps. These do not formalize the full proof.
\section*{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this research and its formal verification.


\begin{thebibliography}{9}
\bibitem{bdn} S. Bachmann, W. Dybalski and P. Naaijkens,
\href{https://arxiv.org/abs/1412.2970}{Lieb--Robinson bounds, Arveson spectrum and Haag--Ruelle scattering theory for gapped quantum spin systems}.
\bibitem{periodic} A. Younso (project director) and OpenAI Codex,
\href{https://hexagonmath.org/abs/2612.13480}{Frustration-Free Counterexamples to Two Periodic Spectral Gap Conjectures}.
\bibitem{Dyson} F. J. Dyson,
\href{https://doi.org/10.1103/PhysRev.110.1460}
{Integral representations of causal commutators},
Phys. Rev. 110 (1958), 1460--1464.
\bibitem{LR} B. Nachtergaele and R. Sims,
\href{https://arxiv.org/abs/math-ph/0506030}
{Lieb--Robinson bounds and the exponential clustering theorem}.
\bibitem{MSW} R. Masaoka, T. Soejima and H. Watanabe,
\href{https://arxiv.org/abs/2406.06414}
{Quadratic dispersion relations in gapless frustration-free systems}.
\bibitem{MSW2} R. Masaoka, T. Soejima and H. Watanabe,
\href{https://arxiv.org/abs/2406.06415}
{Rigorous lower bound on dynamical exponents in gapless
frustration-free systems}.
\end{thebibliography}
\end{document}